\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\title{Extending a Graceful Interval by a Prescribed Forest and One Path}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
Fix a graceful labeling of an $m$-vertex tree. Attach a prescribed forest of $k$ new vertices in $q$ pieces and a path at specified old vertices. A path of any length at least $5120qb+2^{41}k^2$ suffices to retain the old labeling by translation, where $b\le m$ measures the contact depths. Each contact may specify its side independently. The worst-case order $km+k^2$ is sharp for interval preservation, even with more freedom in the extra edges.
\end{abstract}
A graceful order labels the vertices by consecutive ranks starting at zero, with each positive difference up to the number of edges occurring once \cite{rosa}. An $\alpha$-labeling additionally separates the two vertex classes. Work on attaching paths \cite{barr,ext,sub} asks which resulting trees have such labelings. Here we insist that a specified old order survive and permit arbitrary branching in the prescribed pieces. The path arrays build on the idea of simultaneous open ends in \cite{nacu}.
\subsection{1. Statement}

Fix any graceful order of an \(m\)-vertex tree. Give it a forest of \(k\ge1\) new vertices with \(q\) components, one contact from each component to an old vertex. Add a path of length \(L\) at an old vertex. At each contact, including the path start, prescribe independently whether the new neighbor goes below or above the old interval.

Use the virtual positions of the contacts. For an old rank \(f\), these are \(-2f-2\) for a high neighbor and \(2(f-m)+1\) for a low neighbor. Let \(b\) be the greatest of \(\lceil -c/2\rceil\) over these positions, so \(b\le m\).

\textbf{Theorem.} A graceful order exists meeting every prescription, translating the old interval intact, and putting every edge between new vertices across the old interval, provided \[
                 L\ge 5120qb+2^{41}k^2 .
\] More precisely we give a computable even \(D_0\le512qb+2^{38}k^2\). For \textbf{every even} \(D\ge D_0\) and \(L\ge10D\) the free tip can be \(D/2\) ranks in from the extreme of its own side. A given \(\alpha\)-labeling is preserved by choosing the corresponding sides.

The worst-case order for \(m,k\) alone is therefore \(\Theta(km+k^2)\) under these requirements. The lower bound below already uses a path as the old tree and \(k\) new leaves at just two vertices. The stronger lower bound allows arbitrary edges on the new path. It concerns the preservation and crossing requirements. The unrestricted tree may have many other graceful orders.

We first derive a displacement identity and then place the prescribed forest. The difficult step is filling unused positions without closing a cycle. Appendix A gives the required pairing with a one-sided error bound. Appendix B shows how to turn the resulting pieces into one path. Part II proves a lower bound allowing arbitrary edges between the extra vertices.

A \textbf{raw path} of size \(n\) visits \(0,\ldots,n-1\) once and uses sums \(1,3,\ldots,2n-3\). A start \(a\) is possible exactly when \(0\le a<n\), \(2a\ne n-1\) unless \(n=1\), and \(a\) is even for odd \(n\).

Reversing the path and reflecting all the raw ranks are independent symmetries. At even order one can also interchange every consecutive pair \(2j,2j+1\) of ranks at once. Each edge has one end of each parity and retains its sum. At odd order the larger class consists of even indices, so the parity condition is necessary. Summing all the edge sums gives \(p_0+p_{n-1}=n-1\), proving the central endpoint exclusion.

Two orders starting at the same \(a\) concatenate by increasing the second by the size of the first. Indeed at a first size \(l\) the new edge sum is \((l-1-a)+(l+a)=2l-1\). For the endpoint test, reduce by reflection to \(2a<n-1\) except for the singleton. At even order reduce odd \(a\) to \(a-1\) by the simultaneous pair interchange. A reversed block of length \(a+1\) followed by a solution on the remainder works unless the remainder \(r=n-a-1\) has \(2a=r-1\). In that case \(n=3a+2\) with \(a\) even. For \(a>0\) take first the reversed block of size \(a+2\) with all consecutive pairs of ranks interchanged. Its first term is \(a\). The remainder \(2a\) admits the same start. The \(a=0\) case is increasing. These reductions prove the endpoint test.

\subsection{2. A necessary identity}

Complement the old order and exchange the sides if necessary, so the path starts at an odd virtual \(c_0\). This leaves \(b\) unchanged. There are \(N=L+k\) new vertices. Write \(a\) for the number placed below the translated old interval. Positions \(2i\) and \(2j+1\) denote ranks \(a-1-i\) and \(a+m+j\). For each of the \(k\) forest vertices let \(Y_i\) be its position, \(X_i\) the position of its parent, virtual for an old parent. Write \(\sigma(x)=(-1)^x\) and \(e=\sum_i\sigma(Y_i)\). An odd position sum \(s\) gives physical length \(m+(s+1)/2\), also at a virtual contact. Write \(D\) for twice the inward offset of the free tip on its own side. Then in any solution of the specified kind \[
                D=\sum_i(Y_i-X_i)-e^2-c_0-1.                \tag{1}
\]

Indeed every new edge has odd sum, and these sums must be \(-1,1,\ldots,2N-3\). The full new position list is an initial segment of each parity. With even count minus odd count \(v\), its sum is \(\binom N2+v(v-1)/2\). The alternating path begins on an even position, so \(v=e+\mathbf1_{L\text{ odd}}\). If its terminal position is \(z\), adding all edge sums gives \[
      N(N-2)=N(N-1)+v(v-1)+c_0-z-\sum_i(Y_i-X_i).
\] The largest position of the terminal parity is \(N+v-2\) for odd \(L\) and \(N-v-1\) for even \(L\). Subtract \(z\) to obtain (1).

For even \(m,k\) take an \(\alpha\)-labeled path with \(m/2\) vertices on each side. Its ranks \(m/2-1,m/2\) each receive \(k/2\) leaves, with all edges crossing. Start the new path at \(m/2\) with its first vertex low. Then \(c_0=1-m\) and the leaf starts are \(-m\) and \(1-m\) with equal counts. Thus \(e=0\). The \(k\) leaf sums add to at least \(k(k-2)\), the sum of the \(k\) smallest. It follows that \[
            L+k-1\ge D\ge k(k-3)+2km+m-2 .
\] The first inequality uses \(e=0\) and the formulas above. This proves the worst-case lower bound, even for compatible sides of an old \(\alpha\)-labeling.

\subsection{3. Aligning distant contacts}

Sort the forest contacts \(c_1\le\cdots\le c_q\). Put \(p=2q-1\). Choose \(\ell\) as the largest odd positive integer at most \(p/64\) or 1 if none. Take the smallest \(H\ge2048k\) of the form \(p+2t\ell\), \(t\ge0\). Use the parameters \[
 B=128(b+\lfloor H^2/\ell\rfloor)+a,\quad
 a\ge0,\quad \delta\in\{0,2,\ldots,2q-2\}.
\] The last two parameters are for tip control. Start the long path on the first \(B\) positions by the raw path beginning at \(-1-c_0\). It ends at \(B+c_0\). Work relative to \(B\).

Give the root attached at \(c_i\) time \[
             r_i=i+\lceil(c_i-c_1)/2\rceil .
\] If \(q=k\) increase the last time by \(\delta/2\). Always \(r_1=1\). Take that root at \(B-c_i+2r_i-3\), paying sum \(2r_i-3\). These vertices are distinct and all within \(4k\) of the first. Let \(A=r_q-q\le b+k\). At every unused time \(r<r_q\) with \(i\) root edges already placed, use \[
                    r-i-1\ \longrightarrow\ r+i-2 .
\] The sources are \([0,A)\), and the targets increase strictly within \([1,A+p)\). Each edge goes forward. This gives \(p\) paths with high ends \([A,A+p)\) and low ends \[
     U=\{r_i+i-3,r_i+i-2:1\le i\le q\}\setminus\{-1\}.
\] Each path has one end of each kind. An isolated position can serve as both for the moment. The low set consists of 0 and consecutive pairs, so its parity sum is one.

We will shift the origin by \(A+P+F\) where \[
 F=t(p-\ell)/2+\ell\binom t2,\qquad
 P=\lfloor(B-c_1)/2\rfloor-A-10k
\] with \(P\) reduced by one if necessary to make \(O=A+P+F\) even. Here \(F\le H^2/(8\ell)\), \(P>A+p\) and \(0.49B<O<0.52B\). Use \(P\) further jumps of \(p\) with sources beginning at \(A\). Relative to \(A+P\) the high ends are now \(0,\ldots,p-1\), low ends \(U-A-P\), and the next required sum is \(p\).

\subsection{4. Choosing separate jumps}

Choose \(\ell\) distinct \(u_i\in U\) for \(0\le i<\ell\). From low end \(u_i-A-P\) jump to \(p+2i-u_i+A+P\), paying \(p+2i\). Require these destinations to be distinct with at most eight in any residue class modulo \(2\ell\).

Here is an existence proof. For \(\ell=1\) it is immediate. Otherwise choose the \(u_i\) independently uniformly from \(U\). For each pair of times forbid equal inputs or equal destinations, a joint bad event of probability at most \(2/p\). For each nine times forbid a common destination residue. The sum of the probabilities of nine-time events through any fixed time is at most \(1/8!\). Condition on the input there. For each choice of another input, at most one of the \(\ell\) indices gives the required residue. Thus the sum over all other indices of their probabilities of a match is at most one. Taking products over eight distinct indices gives the bound by independence.

For completeness give each bad event weight twice its probability. The sum of weights through any time is less than \(4/64+2/8!\). For any event, the product of one minus the weights of other events meeting its times is at least \((1-4/64-2/8!)^9>1/2\). The local lemma \cite{el} follows here by induction. Condition on avoiding any list of fewer other events, first the disjoint ones, which leave the probability unchanged, and then the neighbors. The denominator for the latter is at least the product of one minus their weights by applying the inductive bound successively. Hence each conditional probability is at most its weight, and the probability of avoiding all events is positive. The implementation uses a quick greedy selection with a finite enumeration fallback.

Now raise the number of high ends from \(p\) to \(H\). At current width \(h_0\), the high ends are \(0,\ldots,h_0-1\) and the next sum is \(h_0+2\ell\). Write \(j=(h_0-\ell)/2\). Send \(0,\ldots,j-1\) to \(h_0+2\ell,\ldots,h_0+2\ell+j-1\) in order and introduce \(\ell\) separate pieces on \[
                     h_0+i,\ h_0+\ell+i,\qquad 0\le i<\ell .
\] These are the next \(j+\ell\) sums. Shift by \(j\) and repeat at width \(h_0+2\ell\). The total shift is \(F\).

Work now relative to \(B+O\). The high ends are \([0,H)\), the other ends are \[
 G=\{p+2i-u_i+A+P-F:0\le i<\ell\},\qquad
 W=\{u-O:u\in U\setminus\{u_i\}\}.
\] The path from the tree waits at \(c_*=c_0-O\), odd. There are exactly \(Q=(H+p)/2\) path components besides it. We have \(\sum_W\sigma-\sum_G\sigma=1\), since each selected jump changes parity and \(O\) is even. Each of \(G\) is a reserved position above the high ends. Each of \(W\) lies below zero.

\subsection{5. The remaining numerical inventories}

Set \(Z=B-c_1-O-H-1\). The first prescribed root is at \(H+Z\) in this frame. Direct substitution gives \[
 \begin{split}
 &0.46B< Z<0.54B,\qquad
   Z-A-24k\le\min G-H\le\max G-H< Z,\\
 &0.45B<g<0.55B\quad(g\in G),\qquad
   0.45B<-w<0.55B\quad(w\in W).
 \end{split}
\] In particular none of the reserved vertices was used by the earlier paths. For \(q<k\) each root is within \(2k\) of \(H+Z\). Give nonroots their positions in parent-first order. Use the first offset from \(H+Z\) at least \(2k+1\) of opposite parity to the parent and avoiding earlier vertices and earlier internal sums. The ordinary offsets are at most \(6k\), since fewer than \(2k\) values are excluded. For the last nonroot use instead the smallest offset of the correct parity at least \(12k+6+\delta\). This exceeds every sum of two earlier offsets. Thus all \(k\) fixed positions form a set \(Y\subset[H+Z,H+Z+20k]\).

Write \(I\) for the sum of the \(k-q\) internal edge sums in this frame. Set \[
\begin{split}
 h&=\sum_Y\sigma,\qquad \phi(x)=x-\sigma(x)h,\qquad
 \beta=q+\ell,\qquad S=H+p=2Q,\\
 J&=2\sum Y-I+\sum G-\sum W-h(h-1)\\
  &\hspace{12mm}-\binom{\beta-p}{2}-\binom{H+\beta}{2}
                         +\binom H2 ,\\
 R&=H+J+\beta .
\end{split}
\] Here \(\binom x2=x(x-1)/2\) for all integers. The notation \(\sum Y\) means the sum of the elements of \(Y\). We have \(1.2qB<J<3qB\). Indeed \(2\sum Y-I\) is twice the sum of the \(q\) root positions plus the sum of the internal child-minus-parent differences. The latter have total absolute value at most \(20k^2\). The \(p\) remaining terms from \(G,W\) are between \(0.45B\) and \(0.55B\) each. The binomial terms and \(h(h-1)\) together have absolute value at most \(5kH+20k^2\), less than \(0.01B\).

We have \(R\equiv h\bmod2\). In detail, in the coordinates before the selected jumps let \(v\) be the number of odd low ends measured relative to \(B+O\). Thus \(v=q-1\). Then \(\sum G-\sum W\equiv v+\ell\) and \(I\equiv k-q\) modulo two. The three binomials together have parity \(q\) because \(p=2q-1\) and \(H\) is odd. This gives \(R\equiv k\equiv h\).

The next \(J\) sums are \(H+2\ell+2j\) for \(0\le j<J\). Remove the \(k-q\) internal sums already specified. For all other edges take

\begin{itemize}
\tightlist
\item
  sources \(x\ge0\) with \(\phi(x)<R-S\), excluding \(Y\), and also \(W\),
\item
  destinations \(v\ge H\) with \(\phi(v)<R\), excluding \(G\) and \(Y\).
\end{itemize}

These sets each have size \(J+q-k\). For either \(r=R,R-S\) the positions \(x\ge0\) with \(\phi(x)<r\) have \((r+h)/2\) even and \((r-h)/2\) odd entries. Their sum is \(\binom r2+h(h-1)/2\). Consequently the two inventories have jointly equal numbers of even and odd entries, by \(\sum_W\sigma-\sum_G\sigma=1\). Their combined sum is \[
 \binom R2+\binom{R-S}2-\binom H2+h(h-1)
               +\sum W-\sum G-2\sum Y=J(J+H+2\ell-1)-I.
\] This is exactly the required sum. We next show these numerical conditions suffice with every ordinary edge increasing in \(\phi\).

\subsection{6. Pairing despite the scattered holes}

Normalize \[
        w=2\ell,\qquad u=x+1-w,\qquad t=v-H.
\] Then \(u+t=2j+1\), by substitution. Since both shifts are odd, the tilt in these new coordinates is \(\psi(u)=u+\sigma(u)h\) and likewise for \(t\). The tilted upper bounds are \(J+1-\beta,\ J+\beta-1\).

Put \(K=\lfloor H/2\rfloor\), \(L_0=K-160k\). Take \(\lambda\) the largest multiple of \(2w\) at most \(Z+K-208k\), and \(\mu=Z+K+208k\). The missing target entries are \(Y-H\) and \(G-H\) below \(\lambda\). The missing sources are \(Y+1-w\) above \(\mu+w+1\). The omitted internal indices lie in \([\lambda,\mu)\). Use \(u=j,\ t=j+1\) for every other index in this middle interval.

For the prefix let \(n=\lambda/w\). In each class \(0\le i<w\) use \[
        j=i+wr,\qquad u=i+1-w+wa,\qquad t=i+wb.
\] This consumes the initial source range \([1-w,\lambda+1-w)\) and target range \([0,\lambda)\) before changes. Temporarily reserve all \(W\) for later. The letters \(a,b\) here are local entries. The parity of the number of classes is immaterial.

For each missing \(t\) replace it by the first unused integer at least \(\mu+2\) congruent to it modulo \(2w\). Within any class modulo \(2w\), the \(Y\) holes have count at most \(1+20k/(2w)\) and the \(G\) holes have count at most eight even modulo \(w\). Thus replacements are at most \(\mu+60k\). In each prefix class choose \(c\) with \(i+1-w+wc\in[\mu+2,\mu+w+1]\) in its prescribed class. Replace one \(a=f\) by \(c\), taking \[
                     f=c-n+\sum(b_{\rm new}-b_{\rm old})
\] over moved entries of this class. Then \(f\equiv c\bmod 2\) and \(0<f<n\). To see the upper bound explicitly, \[
 wf\le 430k+(1+20k/w)(K+268k)+8(A+K+292k)<0.1B .
\] Use \(A\le b_{\rm old\ rank}+k\) with \(b_{\rm old\ rank}\) the depth parameter of §1, \(H\ge2048k\), and \(B\ge128(b_{\rm old\ rank}+\lfloor H^2/\ell\rfloor)\). In particular \(wf<\lambda\).

Before replacement each of \(a,b\) ranges over \([0,n-1]\). The increase in the combined sum is \(n\), with parities unchanged, since \(n\) is even and each change is even. Thus the new combined sum is \(n^2\). Reflecting the two lists as below gives combined sum \(n(n-1)\) and equal odd counts.

Now take \(X=n-1-b,\ T=n-a\). Their moment, parity, upper bounds and zero pair follow exactly in its prescribed class. Explicitly the zero pair has \(a=c,b=2n-1-c\), with corresponding target \(t>2\lambda-\mu-3w-1>Z+20k\). The lower bound on \(T\) is \(-l\) for \(l=\lfloor L_0/w\rfloor\). All missing \(X\) arising from \(Y\) are below \(l\) because \(\lambda-Z\le K-208k\). There may now be at most \textbf{eight} further omissions at or above \(l\), from \(G\). Apply the scattered-omission bound. It gives \[
             u-t\le 1+2w(l+33).
\] Hence \(v-x\ge H-2L_0-67w>2k\).

The map \(\psi\) permutes the integers (swapping parity classes if \(h\) is odd). On every opposite-parity pair it preserves the sum, in either direction. Thus the prefix and middle consume exactly their assigned sums even after the tilt. The reserved replacement sources for the prefix are above \(\mu+1\), and its replacement targets start at \(\mu+2\). In particular the first suffix pair remains available.

For the suffix use \[
        X=\psi(u)-(\mu+2-\beta),\qquad
        T=\psi(t)-(\mu+\beta-1).
\] There remain \(n'=J-\mu\) desired even sums \(0,\ldots,2n'-2\). The two lists have respective upper bounds \(n'-1,n'\), and §5 gives the moment and parity conditions after the translations. The pair \(u=\mu,t=\mu+1\) gives zero. The least remaining \(t\) is at least \(\lambda\), so \(T\ge-L_0\). All \(X\) from \(L_0\) up to \(n'-1\) are present, since \[
        H+Z+20k+1-w+|h|<\mu+2-\beta+L_0 .
\] The extra sources from \(W\) simply give small \(X\) entries. Thus ordered pairing gives \(X-T\le2L_0+2\), whence \(\phi(v)-\phi(x)\ge H+2q-4-2L_0>0\).

All ordinary edges now increase in \(\phi\). They start paths exactly at \(0,H)\), \(W\) and \(G\), since none of those positions is a destination. They end at the last \(S\) tilted positions, so every prescribed open arm has been continued separately.

\subsection{7. Exact length and the free tip}

In the coordinates \(\phi(x)-z\), \(z=R-S-2\), the \(S\) regular open slots are \(2,\ldots,S+1\). The old waiting arm occupies \(1-d\) with \(d=1+z-\phi(c_*)\). This is an even nonnegative displacement, since \(c_*\) is odd, \(R\equiv h\bmod2\), and \(O>0.49B\). The next sum is \(H+2\ell+2J-2z=S+3\). All required positions through the current top are occupied on both sides. Use the {[}four-advance closure to concatenate the \(Q\) pieces with the waiting arm. The displacement becomes \[
           D=d+Q(Q+1),\qquad J\le D\le4qB .
\] For the upper bound use \(d=J+\beta-p-1-c_0+O-h\), \(Q\le1027k\), \(H^2\le\ell(B/128+1)\) and \(\ell\le q\). The number of edges used before closure is \(B+O+J+\ell+(H+1)/2\le 3D\). The joins and advances cost at most \(Q^2+4(D+2)\) and the terminal accepts any remaining length at least \(2D+2\). Thus a path length at least \(10D\) suffices since \(D\ge Q^2+10\). The construction uses exactly its prescribed number of vertices, because all initially separate components are joined. The last raw position is \(D\) positions below the top in its parity, giving physical offset \(D/2\) as before.

At \(a=\delta=0\), let the resulting displacement be \(D_0\). Then \(D_0\le512qb+2^{38}k^2\) by \(4qB\le512qb+512(q/\ell)H^2\), since \(q/\ell\le96\), \(H\le2052k\) and \(D_0\le4qB\). In particular $10D_0\le5120qb+5120\cdot96\cdot2052^2 k^2\le5120qb+2^{41}k^2$. For any construction just completed, the absolute root positions in (1) are \(2B-c_i+2r_i-3\). The nonroots use offsets from the first root. Raising \(B\) by one therefore raises all absolute fixed positions by two. It raises \(D\) by \(2q\). If there is a nonroot, raising the last such leaf by \(\delta\) raises \(D\) by \(\delta\). With only roots the extra time at the last root has exactly the same effect. There is no parity restriction on \(B\) because \(c_0\) is odd. We have proved \[
                         D=D_0+2qa+\delta .
\] This achieves every even displacement from \(D_0\) without changing the prescribed forest. In applying (1) we may first take an arbitrarily long path to calculate \(D\) and then choose any allowed length, as the displacement precedes the final choice of length.

\subsection{Part II. Lower bounds}

We reset the notation. Here length is total added edge count when specified, and the old vertices need not keep their original ranks.

\subsection{1. An inequality allowing full relabeling}

Take an old tree \(H\) on \(m\) vertices, and attach at distinct old vertices \(k\) single leaves and \(r\) additional paths of total length \(L\). All \(k+r\) contacts are distinct. A path is allowed to have length one. Let \(n=m+k+L\) and take \textbf{any} graceful order of the result. Write \[
          E=\sum_{e\in H}\operatorname{length}(e)-\binom m2 .
\] This is nonnegative. Then \[
                       4E+L\ \ge\ 2k(k-1)+r^2.             \tag{1}
\] Neither the labeling of \(H\) nor any crossing rule has been prescribed.

In particular, keeping the old labels consecutive forces \(E=0\). Taking \(k=0\) gives the sharp bound \textbf{at least \(r^2\) new vertices for \(r\) paths}. Taking \(r=1\) gives \(L\ge2k(k-1)+1\) when one path accompanies \(k\) single leaves.

\textbf{Proof.} Double the \(k\) leaf edges, and keep each of the \(L\) other new edges once. In this multigraph \(m-k-r\) vertices have degree zero, \(2r\) have degree one, and all others have degree two. Put \(u=m-k\) and \(t=(n-1)/2\). Bound an edge by the sum of the distances of its two ranks from \(t\). Let \(B(j)\) be the sum of distances of the \(j\) closest ranks to \(t\). With \(Y\) the sum of the \(k\) single leaf lengths and \(P\) the sum of the path lengths in the labeling, we obtain \[
        2Y+P\le 2 B(n)-B(u-r)-B(u+r)
                   \le (n^2-u^2-r^2)/2 .                   \tag{2}
\] Indeed \(B(j)=\lfloor j^2/4\rfloor\) for odd \(n\) and \(\lceil j^2/4\rceil\) for even \(n\). The two subtractions account first for all vertices of degree at most one, then for all isolated vertices.

The left side of (2) is \(\binom n2+Y-\binom m2-E\). Further, \(Y+\binom m2+E\ge\binom{m+k}2\) by distinctness. Substitution gives (1).

\textbf{Rank changes.} If the span of the old labels is \(m-1+d\), then \(E\le(m-1)d\) by summing the largest possible \(m-1\) distinct lengths. If \(h\) old edges have lengths at least \(m\) then \(E\le h(n-1-h)\), by replacing the smallest \(h\) old lengths by the \(h\) largest final lengths. Whenever all but \(j\) old vertices are in an interval of \(m\) ranks, \(h\le j\Delta(H)\). Consequently \[
                 4j\Delta(H)(n-1)\ \ge\ 2k(k-1)+r^2-L .
\] For example give every vertex but one a private leaf on a path of \(m\) old vertices. Even if the order inside the best interval is entirely free, at least \((m-2)/8\) old vertices must be outside it. These trees are caterpillars, so the cost applies to actual graceful extensions. More generally the same lower bound up to a constant holds with bounded old degree, linearly many distinct leaf contacts and \(O(m)\) further path edges.

\subsection{\texorpdfstring{2. Equality for \(r\) paths}{2. Equality for r paths}}

Take \(k=0\) and \(L=r^2\). If the old ranks are consecutive and the bound is attained, at least one path has length one. Indeed \(n=m+r^2\) and \(u\pm r=m\pm r\) have the same parity. Equality in (2) puts the untouched old vertices on the central \(m-r\) ranks, and the \(2r\) path ends immediately around them. All new edges must cross the center. If one endpoint is among the degree-two positions its distance from the center is at least \((m+r+1)/2\). The other endpoint has distance at least \((m-r+1)/2\). Thus the new length \(m\) must join two path ends.

Conversely, for any prescribed graceful order of \(H\) and \(1\le r\le m\) the bound is attained with contacts at \(0,\ldots,r-1\) and lengths \(1,3,\ldots,2r-1\) in a suitable order. Use the layered array with \(r\) pieces. Its sums are the first \(r^2\) positive odd numbers and its ends are the last \(2r\) positions. Every layer creates one length-one path and extends both ends of each older piece by one edge. Give position \(2i\) rank \(i\) and \(2j+1\) rank \(n-1-j\). This gives exactly the lengths \(m,\ldots,n-1\). Every path has one low and one high end. Translate \(H\) by \(r(r-1)/2\), identifying its first \(r\) ranks with the low ends. This uses all the ranks and gives the prescribed old lengths.

\subsection{3. Accounting for the actual ranks}

Now let \(r\) paths of total length \(N\) attach at possibly repeated old ranks in a consecutive old interval. No other vertices are added. Let \(l\) paths start on the low side and \(u\) end there. For a path at old relative rank \(f_i\) let \(\rho_i=m-1-f_i\) if it starts low and \(\rho_i=f_i\) if it starts high. Put \(s=l+u-r\). Let \(x,y\) count new-new edges within the low and within the high side, respectively. Then \[
\begin{split}
 N\ge{}&r+2\sum_i\rho_i+2l(r-l)+(u-l)^2\\
       &+2(m-s)x+2(m+s)y+2xy+(x\bmod2)+(y\bmod2).            \end{split}\tag{3}
\] For \(m\ge r\) all these costs are nonnegative. This also shows that every choice of starting sides requires \(N\ge r+2\sum_i\min(f_i,m-1-f_i)\) in that range.

Index the external ranks on each side by \(0,1,\ldots\) outward from the interval. Let \(T\) be the sum of the tip indices and \(Z\) the sum over same-side edges of the smaller index. The difference between low and high vertex counts is \(s+x-y\) by counting endpoints along the paths, with interior vertices counted twice. Summing lengths via distances from the old midpoint gives the exact identity \[
       N+(s+x-y)^2=2r+2\sum_i\rho_i+2T+2(m+1)(x+y)+4Z .
\] Indeed an external index \(j\) has distance \((m+1)/2+j\) from that midpoint. At a first edge add \((m-1)/2-\rho_i\) to the external distance. At a same-side edge subtract twice the lesser distance from the sum of the two distances. The total required length is \(Nm+\binom N2\).

Now \(T\ge\binom u2+\binom{r-u}2\). Each external index can be the smaller index of at most two same-side edges on its side. Thus the low part of \(4Z\) is at least \(x^2-2x+(x\bmod2)\) and similarly on the high side. Substitution proves (3). For distinct contacts the lower bound \(\sum_i\rho_i\ge\binom l2+\binom{r-l}2\) recovers \(N\ge r^2\).

\subsection{4. A single contact in the middle}

Let \(m=2j+1\). Give the middle old rank \(k\) leaves and one path of length \(L\). Even allowing any starting sides and any internal path edges, if \(k\le m-1\) then \[
                         L\ge(2m-3)k-1.                      \tag{4}
\] If the \(k\) leaves are balanced between the two sides, then for \textbf{all} \(k\) even \[
                         L\ge 2km+k(k-2)-1.                  \tag{5}
\] This gives an alternative worst-case lower bound for the prescribed forest theorem, now allowing arbitrary edges on the same side of the translated interval.

Let \(z\) be the label of the middle old rank, \(t\) the midpoint of the full interval of \(n=m+k+L\) labels, and \(d=|z-t|\). Bound the path sum by twice the sum of the distances of the new path vertices from \(t\) plus \(d\). Subtract this and the old and leaf lengths from twice the total distance of all ranks to \(t\). The result is \[
 \lfloor n/2\rfloor\ge
    j+d+4\sum_{i=1}^{j}(d-i)_+
          +\sum_{v\text{ new leaf}}(2|v-t|-|v-z|),
\] where \(v\) also denotes a leaf label. The first three terms are \(2\sum_{x\text{ old}} |x-t|-\binom m2-d\) by symmetry. The last sum is at least \(km+\binom k2-2kd\) since the leaf lengths are distinct and at least \(m\). For \(k\le2j\), the minimum of \((1-2k)d+4\sum_{i=1}^j(d-i)_+\) over \(d\ge0\) is \(-k(k+1)/2\) at \(d=\lceil k/2\rceil\). This proves (4). In the balanced case \(z\) is a median of the leaf labels, so the last sum is at least \(km+\binom k2\) without the loss \(2kd\). This gives (5).

\subsection{Appendix A. Pairing with a one-sided bound}

Let \(X,T\) be two sets of \(n\) integers with \(X\le n-1\) and \(T\le n\) (elementwise). Suppose we can pair their elements to the sums \(0,2,\ldots,2n-2\). Let \(L\ge0\) be integral. Assume \[
          \min T\ge -L,\qquad [L,n-1]\subseteq X.
\]

\textbf{Theorem.} In order of increasing sums choose the partners \(x_j+t_j=2j\) so that \[
                  x_j\le j+L+\mathbf1_{j\equiv n\bmod 2}.
\] In particular the exceptional steps cannot be consecutive. When \(X=[0,n-1]\), existence of an initial pairing is equivalent to \(\sum T=\binom n2\) and equality of the odd counts in the two sets. The exceptional unit is necessary even with this \(X\), as shown by \(n=6,\ L=1,\ T=\{-1,0,2,3,5,6\}\). Among all 720 permutations of \(X\) just three give the prescribed \(T\), and the minimum of \(\max_j(x_j-j)\) is two.

\subsection{Pair selection without the bound}

Reflect the original sets by replacing \(x,t\) with \(n-1-x,n-t\). At stage \(j\) the remaining sets \(A,B\) of nonnegative integers have size \(h=n-j\), total \(h^2\), and jointly \(h\) odd entries. The required sums are the first \(h\) positive odd numbers.

A largest pair, with sum \(2h-1\), suffices under the numerical conditions. To see this, if there is no such pair, \(A\) and \(2h-1-B\) partition \([0,2h-1]\). The total bounds every entry by \(2h-1\) since the other entries sum to at least \((h-1)^2\). Summing the partition shows \(\sum A=\sum B=h^2/2\). Counting odd entries shows each set has \(h/2\) of them. Thus \(4\mid h\). In particular the failure is impossible for a full initial interval \(A\).

Call a largest pair bad if deleting it leaves no next largest pair, with the last deletion always allowed. If the pair uses \(a\in A\), badness implies \[
 A\uplus(2h-3-B)=[0,2h-3]\uplus\{a,a-2\}
\] as multisets. Thus at most one pair is bad. If the unique largest pair were bad, take \(U=A\setminus\{a\}\) and \(V=(2h-1-B)\setminus\{a\}\). Then \(U\cap V=\varnothing\), whereas \(U,V-2\) partition \([0,2h-3]\). Every \(u\ge2\) in \(U\) then has \(u-2\) in \(U\). The failure condition at size \(h-1\) gives equal counts of the two parities in \(U\), so \(U=[0,h-2]\). This contradicts the required sum \((h-1)^2/2\). A good pair always exists, proving sufficiency by induction. In particular any choice leaving the next sum available can be completed. A bad choice requires \(4\mid n-j-1\).

\subsection{Keeping the order}

Always take a good pair. Let \(t\) be the smallest remaining target and put \(b=j-L\). Initially \(t\ge b\). We maintain \(t\ge b-1\). In the case \(t=b-1\) we will also have \(j\equiv n\bmod2\) and \(t+1\) absent.

\begin{itemize}
\tightlist
\item
  If \(t>b\), any good pair works. If \(t=b-1\), use \(t\). Its partner \(j+L+1\) is beyond all prior choices by the bound so far. It is at most \(n-1\) since a completion exists and any later partner would be even larger. The pair is good by the parity of \(j\). At the next step the minimum is at least \(t+2\).
\item
  Suppose \(t=b\). Use it if its pair is available and good. Otherwise a completion uses \(t\) later, so \(x=j+L\) satisfies \(x+2\le n-1\). If \(x\) is available but the pair is bad then \(t+1\) must be absent. Indeed \(x+1\) remains available for the next step, which would give that next sum. Take any good pair. The next step has the exceptional parity because \(4\mid n-j-1\).
\item
  The remaining possibility at \(t=b\) is that \(x\) was already used. Only an exceptional step at \(j-1\) could have used it. Thus \(j+1\equiv n\bmod2\). If \(t+1\) is present, take it with \(x-1\). This input exists because \(j\ge1\) and the preceding exceptional step and all earlier bounds leave it unused. The next sum is available from \(t,x+2\). If \(t+1\) is absent, use any good pair.
\end{itemize}

In the last two cases, whenever \(t=b\) was skipped the new minimum is \(t\), and \(t+1\) is absent as required. This completes the induction.

\subsection{Scattered omissions}

If instead \(r\) entries of \([L,n-1]\) are missing from \(X\), the same existence hypothesis gives \[
     x_j\le j+L+4r+\mathbf1_{j\equiv n\bmod 2}.
\] Indeed use a nondecreasing running value \(l\), initially \(L\). Before step \(j\) increase it by four while \([j+l-1,j+l+2]\) meets one of the original \(r\) omissions. An omission passed this way is never charged again. If the bound increases, the current minimum target is strictly above \(j-l\), so the invariant restarts with no exceptional case. Otherwise all inputs used in the proof of the invariant are present in the original set whenever in range. An input below the initial \(L\) would only arise at \(j=0\) from the case of a previous exceptional step, which is impossible. The existence and good-pair argument is unchanged.

\subsection{Appendix B. Closing the free pieces}

Use the open positions \[
             D_{s,d}=(1-d,2,\ldots,s)
\] with \(s=2Q+1\) odd and \(d\) even nonnegative. They are the only open ends. The next odd sum to use is \(s+2\), and the available positions are \(s+1,s+2,\ldots\). There is one open path attached to a previously built tree. The other \(Q\) components are paths with two open ends each. Their order in the final path is free. The pairing of the slots by components can be arbitrary.

\textbf{Claim.} All these pieces can be made into one path from the tree. The final width is one and the displacement is \(D=d+Q(Q+1)\). The number of edges used for this is at most \[
                    Q^2+4(D+2).
\] Every further length \(b\ge 2D+2\) is possible. Its final tip is \(D\) positions below the top, hence \(D/2\) ranks in from the extreme on the same side in the physical labeling.

Locally \(R\) fixes slot 1 and interchanges slots \(i,s+2-i\) for \(i>1\). Joining a reflected pair costs \(s-2\) edges, decreases the width by two and increases \(d\) by \(s-1\). When joining \(2,s\) we may send each remaining ordinary slot \(i\) to \(i-1\), by the edge \(i\to s+i-2\). In particular the other reflected pairs stay reflected. Advances \(A,B\) cost \(d+1,d+2\) edges respectively and preserve width and displacement. Their permutations are recalled below.

\textbf{Proof of the join.} Join \(i\) to \(s+2-i\), using the next sum. For the other ordinary slots \(x\) use edges to \(s+y\), \(1\le y\le s-3\), with \(x+y=4,6,\ldots,2s-4\). In fact put \(n=s-3\), \(X=n-y\) and \(T=n+2-x\). The first list is \([0,n-1]\) and the second is \([-1,n]\) minus two numbers summing to \(n-1\). Since \(n\) is even, these omissions have opposite parity. The second list has sum \(\binom n2\) and the same odd count as the first. Apply Appendix A for even sums \(X+T\) from zero through \(2n-2\) (nothing for \(n=0\)). Shift the origin by \(s-1\) to obtain the claimed state.

\subsubsection{Two ways to advance}

At width \(s\) and even displacement \(d\) the active positions are

\[
 D_{s,d}=(1-d,2,\ldots,s).
\]

All positions through \(s\) are already accounted for. The next required odd sum is \(s+2\), measured relative to this origin. An advance with flag \(b=0\) or \(1\) uses \(a=d+1+b\) new vertices and edges, then increases the origin by \(a\). Denote these advances by \(A,B\) respectively. In this section write \(N=s-2\). Join \(1-d\) to \(s+d+1\). Also draw the edges

\[
 X(j)=3+j-b(-1)^j\ \longrightarrow\ s+1+j+b(-1)^j=X(j+N),
 \qquad 0\le j<d+b.
\]

The first sum is \(s+2\) and the others give the next \(d+b\) sums. The targets are exactly \(s+1,\ldots,s+a\), since the alternation interchanges consecutive entries with the last jump accounting for the skipped \(s+d+1\) when \(b=1\). The old slot \(2+b\) stays put and becomes the displaced first slot. The displaced slot reaches \(s-b\) in the new frame. Positions \(X(j)\) for \(0\le j<N\) are the remaining old slots. Following each residue class of \(j\) modulo \(N\) proves that these are paths and that the number of edges gained from \(X(j)\) is

\[
 k_j=\#\{0\le t<d+b:t\equiv j\bmod N\}.
\]

In particular no path gains more than \(K_s=\lceil(d+2)/N\rceil\). The position in the new frame is \(X(j+Nk_j)-a\).

For \(B\) interchange indices \(2,3\) then \(4,5\) and so on through \(s-1,s\) in both frames. For \(A\) keep the indices. In these coordinates the permutation is

\[
 2\to1\to s,\qquad
 i\mapsto 2+((i-2-a)\bmod N)\quad(3\le i\le s).
\]

\subsubsection{A blocked state}

Whenever a reflected pair belongs to two different components, join it. This preserves the hypotheses. If no join is possible and \(s>1\), the path attached to the old tree is in slot 1, and the matching of the remaining ends is exactly \(R\).

Write \(N=s-2\). Apply \(A\). In coordinates with residue \(j\) represented by \(j+2\) for \(0\le j<N\), this permutation is subtraction of \(d+1\) modulo \(N\) with two extra positions on the cycle of zero. The successor of 2 is 1, then \(s\), then the original successor of 2. The permutation \(B\) has the same description with \(d+2\) after interchanging \(2,3\), then \(4,5\), and so on through \(s-1,s\). These interchanges commute with \(R\). In either case the permutation \(P\) has only odd cycles, and \(RPR=P^{-1}\).

After \(P\) consider the graph of the two matchings \[
                         PRP^{-1},\quad R.
\] Fixed points mean unmatched ends, and parallel edges are retained. The first matching records actual components and the second the intended joins. Its components are exactly the orbits of \(\langle P,R\rangle\). Indeed the product of the matchings is \(P^2\), and \(P\) has odd order. Each component is a cycle except the one containing slot 1, which is a path with the two unmatched ends. The path does not close into a cycle even when all of its intended joins are used.

For \(P=A\) set \(g=\gcd(d+1,N)\). The orbits are indexed by residues modulo \(g\) up to sign, with the two extra slots in the zero orbit. Now join the outermost pair \(2,s\) successively until the width reaches \(g+2\). In the original coordinates the retained reflected pairs have smaller residue \[
              (N-g)/2,\ (N-g)/2+1,\ldots,(N-1)/2.
\] There is exactly one per orbit, the first in the zero orbit. Thus no cycle has been completed. Every join is legal. The remaining nonzero orbits each give one component paired by reflection. In the zero orbit the three slots left are 1 and the two outside ordinary slots, one occupied by the attached path and the other two paired together.

If \(g=1\) the final reflected join is legal and we are done. Otherwise the displacement \(d'\) has increased by \(((N+2)^2-(g+2)^2)/4\), a multiple of the odd number \(g\). At width \(g+2\), advance \(A\) now rotates just the three special slots. At most two advances restore the blocked matching with slot 1 unpaired. Use \(B\). Since \(\gcd(d'+2,g)=1\), the graph of the two matchings is just one path, so successive outside joins finish.

There were at most four advances. The joins themselves cost \(1+3+\cdots+(2Q-1)=Q^2\). The increase in displacement is \(2+4+\cdots+2Q\). At width one use the raw path on the next \(b\) positions, beginning at local \(2+D\) and ending at \(b+1-D\). Its first edge from \(1-D\) gives 3 and the others give \(5,7,\ldots,2b+1\). This proves the claim.

\subsubsection{The layered array for Part II}

A useful supply consists of \(t\) path pieces on \(0,\ldots,t(t+1)-1\) whose sums are \(1,3,\ldots,2t^2-1\) and whose ends are the last \(2t\) positions. Start with nothing. At layer \(j\) let \(a=(j-2)(j-1)\) and \(m=2j-2\). In coordinates relative to \(a\) send \(0,\ldots,m-1\) to \(m+1,\ldots,2m\) in order and join \(m\) to \(2m+1\). These are exactly the next \(2j-1\) sums and give the claimed ends by induction. Each layer puts its new pair outside the old ends, which stay in order.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/graceful-interval-extensions/tree/v1.0}{versioned repository} includes the source and replay instructions. Python exercises the pairing, closure, contact allocation and equality cases. Lean checks the closure budget and position conversion. The Lean checks cover individual steps only.
\section*{Research support}
I welcome support from AI research laboratories, particularly access to advanced models and computing time to extend this work and its formal verification.

\end{document}